\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,xcolor}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
            urlcolor=blue!40!black]{hyperref}

\newcommand{\manuscripttitle}{Nested masks for Kazhdan--Lusztig polynomials}
\newcommand{\manuscriptkeywords}{Kazhdan--Lusztig polynomials, Deodhar masks, Bruhat order, Soergel bimodules}
\hypersetup{
  pdftitle={\manuscripttitle},
  pdfauthor={Joseph M. Shunia},
  pdfsubject={A nonrecursive counting rule and compatible injections on Bruhat intervals},
  pdfkeywords={\manuscriptkeywords}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title{\vspace{-1.5\baselineskip}%
  \manuscripttitle}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States.
  Email: \href{mailto:jshunia@gmail.com}{\texttt{jshunia@gmail.com}}.}}
\date{December 11, 2026}

\begin{document}
\maketitle
\vspace{-\baselineskip}

\begin{abstract}
We give a nonrecursive rule for selecting subexpressions of any reduced
word in a Coxeter system. At each endpoint their defect enumerator is
the ordinary Kazhdan--Lusztig polynomial. The test uses decreasing walks
on the word and two finite systems of integer balances. Its proof identifies
a basis of the endpoint image indexed by defect sets and removes the
complement of the top Soergel summand by one generic endomorphism.
The same order on position sets works at every endpoint. Consequently,
moving down in Bruhat order gives compatible injections of the selected
subexpressions that preserve every defect position.
\\[2mm]
{\bf 2020 Mathematics Subject Classification:} 05E10 (primary), 20C08, 20F55 (secondary).
\\[2mm]
{\bf Keywords:} \manuscriptkeywords.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the symmetric group $S_4$, write $i$ for the adjacent transposition
$(i,i+1)$. The reduced word $12321$ has four subexpressions with product
the identity. Recording a selected letter by a one, they are
\[
                 00000,\qquad 01010,\qquad 10001,\qquad 11011.
\]
In each of the middle two masks, one position is a descent for the
product selected so far. Both would therefore contribute $q$ to a count
by defects. The polynomial is $1+q$. Which of the two masks should one
keep? The rule below keeps $10001$. Section~\ref{sec:example} derives
the choice from the word alone.

Brenti's Problem~1.10 asks for an explicit nonrecursive combinatorial
interpretation of the Kazhdan--Lusztig polynomials~\cite{brenti}.
ProofAtlas~\cite{atlas} lists this question under its original
rank~465. We specify the set directly, without first computing the
polynomial or selecting masks for shorter words.
Deodhar~\cite{deodhar} gave the framework of weighted subexpressions
and a recursive selection. Keeping every mask works in special cases,
including the $321$-hexagon-avoiding permutations of
Billey and Warrington~\cite[Theorem~1]{bw}. Jones and Woo~\cite{jw}
give explicit mask formulas for cograssmannian permutations. In general,
Brenti and Caselli~\cite[Theorem~5.1]{bc} give a nonrecursive expansion
with signed terms, and Scott and Sprowl~\cite[pp.~3--4 of the linked version]{ss} compute an
individual basis element by successive subtractions.

Let $(W,S)$ be a Coxeter system with length function $\ell$ and Bruhat
order $\le$. Fix a reduced word $\mathbf{s}=s_1\cdots s_m$ for $v$.
For a mask $\epsilon\in\{0,1\}^m$ put
\[
 w_i(\epsilon)=s_1^{\epsilon_1}\cdots s_i^{\epsilon_i},
 \qquad w_0(\epsilon)=1,\qquad
 \Omega_x=\{\epsilon:w_m(\epsilon)=x\}.
\]
Its \emph{defect set} and \emph{defect number} are
\[
 D(\epsilon)=\{i:w_{i-1}(\epsilon)s_i<w_{i-1}(\epsilon)\},
 \qquad d(\epsilon)=|D(\epsilon)|.
\]
The bit at the position being tested does not enter the descent test.

\begin{theorem}\label{thm:main}
For every Coxeter system and every reduced word $\mathbf{s}$ for $v$,
let $M_x\subseteq\Omega_x$ consist of the masks satisfying the finite
test of Section~\ref{sec:rule}. For each $x\le v$ one has
\begin{equation}\label{eq:count}
                   P_{x,v}(q)=\sum_{\epsilon\in M_x}q^{d(\epsilon)}
\end{equation}
for the ordinary equal-parameter Kazhdan--Lusztig polynomial.
The map $D$ is injective on each $M_x$, and
\begin{equation}\label{eq:nesting}
              D(M_y)\subseteq D(M_x)\qquad(x\le y\le v).
\end{equation}
If $m>0$, the union of the $M_x$ is closed under flipping the last bit.
\end{theorem}

Jones and Woo~\cite[Lemma~3.4]{jw} showed that a prescribed defect set
occurs at most once at each endpoint and that its endpoints form a
lower ideal in Bruhat order. These facts concern the full set of masks.
Equation~\eqref{eq:nesting} says that the lower-ideal property survives
selection. As they explain in \cite[Remark~5.13]{jw}, knowing the
dimensions of the intersection cohomology spaces alone leaves the
representatives and last-bit symmetry undetermined.

We remove the extra dimensions by one generic map, then specify
representatives by one order on the position sets at all endpoints.
Each mask can be tested without knowing the outcome for any other mask.

Libedinsky and Williamson~\cite[Theorem~1.1 and Problem~1.2]{lw}
formulate a closely related basis selection using canonical light leaves.
Our columns are monomials in position coordinates. We do not identify
the selected masks with a basis under their specified map. Our proof
uses Soergel's categorification and Hom formula~\cite{soergel} and the
character theorem of Elias and Williamson~\cite[Theorem~1.1]{ew}.
Thus \eqref{eq:count} uses the same theory that proves positivity.

The inclusions \eqref{eq:nesting} realize the coefficientwise
monotonicity proved by Plaza~\cite[Theorem~5.7 in the linked version]{plaza}. They give
injections $M_y\to M_x$ that compose along chains. Each injection preserves all the defect positions in the fixed word. The test involves the whole word and can be large. The
stronger question of a polynomial-time membership test, in the spirit
of Pak's complexity criterion~\cite{pak}, remains open here.

\section{The finite test}\label{sec:rule}

Write $I$ for the alphabet of letters occurring in $\mathbf{s}$. For two
sets of positions of the same size, put $A\prec B$ if $A$ contains
the last position at which they differ. Equivalently, order by
decreasing $\sum_{i\in A}2^{i-1}$. We shall test a mask only against
sets of the same size as its defect set.

The data in the test are counts of walks and integer colors. The first
system of balances specifies allowed transfers of subsets of positions.
The second asks for a coloring that balances those transfers, vanishes
on all earlier subsets and detects the candidate. Only the existence of
such a coloring matters. A successful mask is counted once.

\subsection{Jump counts and colors}

For a simply laced system all counts and colors below are signed integers.
The following convention handles arbitrary Coxeter entries $m_{ab}$.
Let $h$ be the least common multiple of the $2m_{ab}$ for
$a,b\in I$ with $3<m_{ab}<\infty$, taking $h=1$ for an empty list.
A count has an integer slot at each residue modulo $h$. Denote by
$[r]$ the vector supported at $r$ with value one there. Add counts
componentwise and multiply by cyclic convolution, so that
$[r][s]=[r+s]$.

Give a jump between letters $a,b$ the count
\begin{equation}\label{eq:jumps}
 J_{ab}=\begin{cases}
     -2[0] & a=b,\\
     0 & m_{ab}=2,\\
     {[0]} & m_{ab}=3,\\
     {[k]+[-k]},\quad k=h/(2m_{ab}) & 3<m_{ab}<\infty,\\
     2[0] & m_{ab}=\infty .
 \end{cases}
\end{equation}
Multiply the counts along a walk, using $[0]$ for the empty product.
Sum over alternatives. Each variable color is a count required to sum
to zero over every coset of the subgroup of order $p$ in
$\mathbb Z/h\mathbb Z$, for each prime $p\mid h$. For $h=1$ there are
no restrictions. The fixed counts in \eqref{eq:jumps} are unrestricted.

For a homogeneous integer system a \emph{circuit} is a nonzero integral
solution of inclusion-minimal support with greatest common divisor of
its absolute entries equal to one. Use individual slots for the support
and include the coset equations. Allow both signs.

\begin{lemma}\label{lem:circuits}
In a system with $l$ slots and coefficients of absolute value at most
$H\ge1$, all circuit entries have absolute value at most $l!H^l$.
The circuits span the rational solution space.
\end{lemma}

\begin{proof}
On a minimal support of size $r$ the nullity is one. Two independent
rational solutions would allow a nonzero combination eliminating one
coordinate, which can be scaled to an integral solution. Take $r-1$
independent rows on this support. Their signed maximal minors give
a nonzero kernel vector, with the empty minor equal to one. Divide
by the greatest common divisor and use the determinant expansion to
obtain the bound. From any rational solution subtract a multiple of
a circuit supported on its nonzero slots to eliminate one of them.
Iteration proves spanning.
\end{proof}

\subsection{The first balance system}

A \emph{shape} $(A,\mu)$ consists of a subset of positions and a
multiset of letters in $I$. Its size is $|A|+|\mu|$. Abbreviate
$(A,\varnothing)$ to $A$. A slide of a letter $a$ starts at any
$i$ with $s_i=a$. From $i$ it may jump to any $j<i$ with count
$J_{s_j s_i}$. Walk strictly to the left. Each position before the
terminal one must be in $A$. There are two possible endings.
\begin{itemize}
 \item End outside $A$ and add the terminal position to $A$.
 \item End inside $A$ and add the terminal letter to $\mu$.
\end{itemize}
A walk of length zero is allowed. Write $S_a$ for the counted
transition on shapes. For example, on the word $121$ a slide of $1$
from the shape $\{3\}$ gives
\[
           -\{1,3\}+\{2,3\}+(\{3\},\{1\}).
\]
The start at position $1$ adds that position. The start at position $3$
can stop there or jump to $1$ or $2$ with counts $-2$ and $1$.

A \emph{transfer} $F$ has one variable color $F_{B,\nu;A}$ for each
transition from $A$ to $(B,\nu)$ of the same size. From $(A,\mu)$
use that same color for the transition to $(B,\mu+\nu)$. Impose the
following conditions.
\begin{enumerate}
 \item All colors out of the empty subset vanish.
 \item For every subset $A$, letter $a$ and output shape, sliding
 $a$ and then transferring gives the same total as transferring and
 then sliding $a$.
\end{enumerate}
The totals use products of successive counts. Only shapes of size at
most $m+1$ occur. Let $\mathcal F$ consist of the circuits of this first
system together with the zero transfer. These depend solely on the word.

\subsection{Reading shapes at an endpoint}

For a shape $(A,\mu)$ of size $d$, make a table $E(A,\mu)$ whose cells
are pairs $(\tau,\lambda)$ with $\tau\in\Omega_x$ and $\lambda$ a
multiset of $d$ letters of $I$. For each $i\in A$ take a strictly
decreasing walk starting at $i$, possibly of length zero. Every position
of every walk, including its start and end, must be selected by $\tau$.
The walks may intersect. Multiply all jump counts and place the result
in the cell whose multiset is $\mu$ plus the terminal letters, one from
each walk. Sum over all choices. Write $E(A)=E(A,\varnothing)$.

For example, in the row $\tau=101$ of $121$, the walk from position $3$
can stop there or jump directly to $1$. Thus $E(\{3\})$ has entry
$1-2=-1$ at $(101,\{1\})$ and zero at $(101,\{2\})$.

\subsection{The second balance system}

Test $\epsilon\in\Omega_x$ with $d=d(\epsilon)$ and $N=\binom{m}{d}$.
Call a multiset $\eta$ of $N$ members of $\mathcal F$ a \emph{tag}.
For each tag assign a variable color to each cell. Write $R_\eta(A,\mu)$ for the sum of
these colors times the respective entries of $E(A,\mu)$, and put
$R_\eta(A)=R_\eta(A,\varnothing)$. Impose the following balances.
\begin{enumerate}
 \item For every size-$d$ shape with $\mu\ne\varnothing$,
 $R_\eta(A,\mu)=0$ for all $\eta$.
 \item For every $d$-subset $A\prec D(\epsilon)$, $R_\eta(A)=0$ for
 all $\eta$. This includes sets that occur as no mask's defect set.
 \item For each $d$-subset $A$ and every multiset $\xi$ of $N+1$
 transfers in $\mathcal F$, require
 \begin{equation}\label{eq:tags}
       \sum_{F\in\operatorname{supp}\xi}\ \sum_{|B|=d}
          F_{B,\varnothing;A}\,R_{\xi-\{F\}}(B)=0 .
 \end{equation}
 Each distinct $F$ occurs once in the outer sum.
\end{enumerate}

\noindent\textbf{Selection rule.}
Keep $\epsilon$ if some circuit of the second system has
$R_\eta(D(\epsilon))\ne0$ for some $\eta$.

Both systems are linear in their own variable slots. Lemma~\ref{lem:circuits}
therefore makes the test a bounded finite search. In particular, every
support admitting a nonzero solution contains a circuit support, so
minimality can also be checked within the bound. For the empty word,
the only transfer is zero, the sole table entry is $[0]$, and the empty
mask passes. All signed counts occur inside the test. The enumerator
\eqref{eq:count} has one positive term per selected mask.

\section{A linear test with one generic transfer}\label{sec:linear}

Let $\zeta=\exp(2\pi i/h)$ and $K=\mathbb Q(\zeta)$. Evaluate the slot
$[r]$ as $\zeta^r$. We use the same symbols for evaluated counts.
In particular $J_{ab}=2\cos(\pi/m_{ab})$, with $m_{aa}=1$ and the
usual convention at infinity.

\begin{lemma}\label{lem:field}
Evaluation identifies the space of rational colors satisfying the
coset equations with $K$ as a rational vector space. The space of such
colors is an ideal in the rational convolution algebra.
\end{lemma}

\begin{proof}
Translation preserves all coset equations, proving the ideal assertion.
After complexification the coset sums for $p$ set precisely the Fourier
components at multiples of $p$ to zero. Indeed a character of frequency
$j$ sums to $p$ on the subgroup of order $p$ when $p\mid j$, and to
zero otherwise. The remaining dimension is $\varphi(h)$. A rational
color evaluating to zero vanishes at all primitive frequencies by
Galois conjugacy. Hence it vanishes by Fourier inversion. This proves
the claim since $[K:\mathbb Q]=\varphi(h)$. The argument includes $h=1$.
\end{proof}

In any balance, each term contains a variable color. The ideal property
therefore lets us check the equation after evaluation. Conversely, lift
each variable of a $K$-solution by Lemma~\ref{lem:field} and clear
denominators. By Lemma~\ref{lem:circuits} the evaluated first circuits
span the transfer space over $K$. For the second system a response at a
given index can be nonzero over $K$ if and only if some circuit
has nonzero response at that same index.

Introduce independent variables $Y_F$ for $F\in\mathcal F$. The zero
transfer supplies a variable even when every transfer vanishes. For
each $d$-subset $A$ form the column
\begin{equation}\label{eq:genericcolumns}
             G_A=\sum_{F\in\mathcal F}Y_F
                       \sum_{|B|=d} F_{B,\varnothing;A}\,E(B).
\end{equation}
View the tables as columns indexed by cells. For a candidate with
defect set $D$, let $U_D$ be the span over $K(Y)$ of these three families.
\begin{itemize}
 \item all $E(A,\mu)$ of size $d$ with $\mu\ne\varnothing$,
 \item all $E(A)$ with $|A|=d$ and $A\prec D$,
 \item the columns $G_A$ for all $d$-subsets $A$.
\end{itemize}

\begin{proposition}\label{prop:span}
A mask of defect set $D$ passes the selection rule precisely when
\begin{equation}\label{eq:outside}
                             E(D)\notin U_D .
\end{equation}
The test is unchanged under extension of the coefficient field or
replacement of $\mathcal F$ by any finite nonempty spanning family of
transfers with independent parameters.
\end{proposition}

\begin{proof}
A multiset $\eta$ records the monomial $Y^\eta$. Interpret the colors
at its cells as coefficients of this monomial in a row of homogeneous
polynomials of degree $N$. Equation~\eqref{eq:tags} is exactly the
coefficient of $Y^\xi$ in the product of this row with $G_A$. Each
variable that divides $Y^\xi$ occurs once in extracting this coefficient.
The other balances say that the row kills the constant generators of
$U_D$. A nonzero response at $D$ proves \eqref{eq:outside}.

Conversely, choose a basis of $U_D$ among its displayed generators.
Under \eqref{eq:outside}, adjoining $E(D)$ gives independent columns.
Restrict to rows giving a nonzero square minor and expand in the last
column. The cofactor row, extended by zero on the other cells, kills
$U_D$ and detects $E(D)$. All its nonzero entries are homogeneous of
the same degree, namely the number of chosen $G_A$ columns, at most
$N$. Multiply by a monomial to reach degree $N$. This supplies a
coloring, hence a separating circuit, including when $U_D=0$.

Finally the test compares ranks, so an extension of scalars preserves
it. A spanning family gives a surjective linear parametrization of the
transfer space. Pullback along it preserves which polynomial minors
vanish identically, by substitution of a linear right inverse.
\end{proof}

The tags implement \emph{one} generic operator. Taking the sum of the
images of a basis of operators is a different operation. For instance,
the two maps from a line to a plane sending $1$ to its two coordinate
vectors have images spanning the plane, whereas their generic
combination has one-dimensional image.

\section{The algebra of position columns}\label{sec:columns}

By the subword property, $x\le v$ belongs to the standard parabolic
subgroup on $I$. Length and Bruhat order there are inherited
\cite[Sections~2.2 and 2.4]{bb}. Its Hecke algebra embeds compatibly
with the standard basis and bar. Uniqueness of the triangular
bar-invariant basis therefore gives the same polynomials. This reduces
even an infinite simple set to finite rank. For matrix input one can
choose a single word for $v$, for example the lexicographically least
reduced expression. The word property~\cite[Theorem~3.3.1]{bb}
permits all word comparisons by braid moves and adjacent equal-letter
deletions on words of bounded length.

\subsection{Evaluation on masks}

Use the minimal real reflection faithful realization in
\cite[Section~3.1]{ew}, extended to $\mathbb C$. Its simple roots
$X_a\in\mathfrak h^*$ and simple coroots $\alpha_a^\vee\in\mathfrak h$
are independent in their respective spaces, and
$\langle X_b,\alpha_a^\vee\rangle=-J_{ab}$. This includes the value
$-2$ at infinity. Extra coordinates beyond the simple roots may be
needed when the Cartan matrix is singular. Let
$R=\operatorname{Sym}(\mathfrak h^*)$ and let $R_+$ be its positive
ideal. Use polynomial degree, so linear forms have degree one, until
we discuss the graded shift in Section~\ref{sec:top}.

For a word, possibly nonreduced, consider the unshifted Bott--Samelson
algebra
\[
 B=R\otimes_{R^{s_1}}R\otimes_{R^{s_2}}\cdots\otimes_{R^{s_m}}R .
\]
On a mask $\tau$ evaluate $f_0\otimes\cdots\otimes f_m$ as
$\prod_{i=0}^m w_i(\tau)f_i$. The two neighboring actions agree on
the intervening invariants. Write
\[
 \beta_i(\tau)=w_{i-1}(\tau)X_{s_i},\qquad
 z_i(\tau)=\tau_i\beta_i(\tau),\qquad z_A=\prod_{i\in A}z_i .
\]
To obtain $z_i$ in $B$, take the difference of the copies at vertices
$i-1$ and $i$ of a linear form pairing to one with
$\alpha_{s_i}^\vee$.

\begin{lemma}\label{lem:coordinates}
The elements $z_A$ are a homogeneous left $R$-basis of $B$. Evaluation
is injective and becomes an isomorphism onto all mask rows over the
fraction field of $R$. In these coordinates
\begin{equation}\label{eq:roots}
 \beta_i=X_{s_i}+\sum_{j<i}J_{s_j s_i}z_j,\qquad z_i^2=z_i\beta_i.
\end{equation}
Right multiplication by a linear form $\lambda$ is multiplication by
\begin{equation}\label{eq:right}
            \lambda-\sum_i\langle\lambda,\alpha_{s_i}^\vee\rangle z_i .
\end{equation}
\end{lemma}

\begin{proof}
At each extension the last copy of $R$ is free over the reflection
invariants on $1$ and the chosen linear form. Indeed that form differs
from half the simple root by an invariant. Changing to $1,z_i$ over
the preceding tensor factors is triangular with invertible diagonal.
This proves the basis assertion. In the evaluation matrix $z_A$ is
zero unless every member of $A$ is selected. The diagonal entries
ordered by subset size are products of nonzero roots. This proves
both assertions about evaluation. For a linear form $\lambda$ the
difference $w_{i-1}(\tau)\lambda-w_i(\tau)\lambda$ is precisely
$\langle\lambda,\alpha_{s_i}^\vee\rangle z_i(\tau)$. Telescoping
proves \eqref{eq:right} and the formula for $\beta_i$. The square
relation holds on every row.
\end{proof}

\subsection{Transfers and endpoint images}

For an endpoint $x$ let $L_x(B)$ be the image on its mask rows, and set
\[
                    V_x(B)=L_x(B)/R_+L_x(B).
\]
It matters here that the quotient is taken \emph{inside the image}.
For example a positive-degree column may have all entries in $R_+$
and still give a nonzero class in $V_x(B)$.

A bimodule endomorphism of $B$ acts on each $L_x(B)$. Over the fraction
field the right actions on the rows are twisted by their endpoints.
Distinct endpoints give distinct twists by faithfulness, so a bimodule
map preserves the blocks. This proves the assertion on images before
localization as well. For a direct summand $T$ of $B$, use the images
of $T$ to define $L_x(T)$ and $V_x(T)$. Both constructions respect
split direct sums since the projections act on the images.

\begin{proposition}\label{prop:transfer}
In each degree $d$ the span of all size-$d$ tables at $x$, modulo
those with a nonempty extra multiset, identifies over $\mathbb C$ with
$V_x(B)_d$. On the spaces $V_x(B)$ the complex span of the evaluated
transfers induces exactly the simultaneous actions of degree-zero
bimodule endomorphisms of $B$ killing the unit.
\end{proposition}

\begin{proof}
Write $X^\mu$ for the product of simple roots with multiplicities
$\mu$. Expanding \eqref{eq:roots} along decreasing selected walks
shows that $E(A,\mu)$ is the table of coefficients of $X^\mu z_A$
at $x$. The polynomial ring on the $X_a$ suffices for all these
columns. Adjoining any remaining coordinates extends their image
by scalars, since polynomial extension is flat. Reduction at the
origin therefore gives the asserted quotient.

Multiplication by $\sum_{i:s_i=a}z_i$ implements a slide of $a$.
A repeated position uses $z_i^2=z_i\beta_i$ and either contributes
$X_{s_i}$ or makes a jump to a smaller position. This is exactly the
stopping rule of Section~\ref{sec:rule}. By \eqref{eq:right} and
independence of the simple coroots, a left-linear map commutes with
the right action precisely when it commutes with these slides. To
isolate one slide, choose a linear form pairing to one with its
coroot and to zero with the others. The rule of carrying along the
extra multiset is left linearity, and equality of sizes is preservation
of degree.

Thus over $\mathbb C$ the first balance system describes all such
endomorphisms with entries in the simple-root variables. Its solutions
are spanned by the evaluated circuits by Lemmas~\ref{lem:circuits}
and~\ref{lem:field} and extension of scalars.
For a general such endomorphism set the remaining variables in its
entries to zero. This preserves the slide equations since their
coefficients involve only simple roots. The difference sends $B$
into $R_+B$ and hence induces zero on every $V_x(B)$. This proves
the assertion simultaneously, including in the singular case.
\end{proof}

\section{Defect bases and divisibility along a reflection}\label{sec:fibre}

We prove a basis statement and a divisibility statement together.
The splitting at the last letter has a geometric antecedent in
H\"arterich's description of the cohomology of a Bott--Samelson
fibre~\cite[Corollary~8.2]{har}. See also Shchigolev~\cite{shch}
for bases in equivariant cohomology. The argument here uses the
position columns for arbitrary Coxeter systems.

We use the standard correspondence between positive roots and
reflections and the sign criterion~\cite[Propositions~4.4.5--4.4.6]{bb}.
If $r$ has positive root $\alpha$, then $ry<y$ exactly when
$y^{-1}\alpha$ is negative. A simple reflection sends positive roots
other than its own to positive roots. These facts apply on the simple-root
span of our realization, with the usual symmetric geometric form.
In particular roots on the same line agree up to sign, since they
have equal nonzero squared norm for that form.

\begin{proposition}\label{prop:fibre}
For every word and every $y\in W$ the following statements hold.
\begin{enumerate}
 \item The family $(z_{D(\epsilon)}|_y)_{\epsilon\in\Omega_y}$ is a
 homogeneous left $R$-basis of $L_y(B)$.
 \item If $x=ry<y$ and $\alpha$ is the positive root of $r$, then
 \begin{equation}\label{eq:divide}
       f\in B,\quad f|_x=0\quad\Longrightarrow\quad
                                  f|_y\in\alpha L_y(B).
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Use induction on the word length. For the empty word the only
nonempty set of rows is at the identity, and \eqref{eq:divide}
has zero target. For the induction step let $s=s_m$ and use primes
for the prefix, so $L'_u=L_u(B')$. By Lemma~\ref{lem:coordinates}
write $f=p+z_m q$ with $p,q\in B'$.

For an endpoint $t$ order the two elements $t,ts$ as $t^-<t^+$ and
put $\beta=t^-X_s$. This is a positive root. Split the rows by
penultimate product $t^-$ or $t^+$. The values $a_-,a_+$ of $z_m$
are constant on the respective parts, with the following formal values
even for empty parts.
\[
 \begin{array}{c|rr}
       & a_- & a_+\\ \hline
 t=t^- & 0 & -\beta\\
 t=t^+ & \beta & 0
 \end{array}
 \qquad\qquad a_+-a_-=-\beta .
\]
Only the second part has a defect at the last position.

Regard $L_t(B)$ as a submodule of $L'_{t^-}\oplus L'_{t^+}$.
Projection onto the first part is surjective and its kernel is
\begin{equation}\label{eq:kernel}
                          0\oplus\beta L'_{t^+}.
\end{equation}
Indeed the first part vanishes exactly when $(p+a_-q)|_{t^-}=0$.
The reflection with root $\beta$ takes $t^+$ to $t^-$. By the
induction hypothesis \eqref{eq:divide}, $(p+a_-q)|_{t^+}$ belongs
to $\beta L'_{t^+}$. The same holds for $(p+a_+q)|_{t^+}$.
Conversely $(a_--z_m)q$ realizes every pair in \eqref{eq:kernel}.

Lift the first prefix basis by its monomials. Multiply the second
prefix basis by $z_m-a_-$ to get a basis of the kernel. Together
these form a homogeneous basis. In the second family replace
$(z_m-a_-)z_D$ by $z_mz_D$. Indeed $z_D$ itself expands in this
basis using only elements of degree at most $|D|$ by homogeneity.
The correction $a_-z_D$ therefore uses strictly earlier basis
degrees than $|D|+1$. The change is triangular with diagonal one.
The resulting family is exactly the required defect basis at $t$.
An empty part contributes a zero module throughout.

To prove \eqref{eq:divide} at the new length take $t=y$. First
suppose $\alpha=\beta$. Then $x=y^-$ and $y=y^+$. Vanishing at $x$
says that $p|_x=0$ and $(p-\beta q)|_y=0$ on the prefix. The pair
at $y$ is consequently
\[
                ((p+\beta q)|_x,p|_y)=\beta(q|_x,q|_y).
\]
This is $\beta$ times the restriction of $q$ from the whole word.

Now suppose $\alpha\ne\beta$, so the roots are nonproportional.
For either last bit $e\in\{0,1\}$ set $w=ys^e$. We have $rw<w$,
since $y^{-1}\alpha$ is negative and cannot be $-X_s$ in this case.
The condition at $x$ with last bit $e$ says that
$p+e(rwX_s)q$ vanishes at $rw$ on the prefix. Its restriction to $w$
lies in $\alpha L'_w$ by induction. The difference $wX_s-rwX_s$ is
a scalar multiple of $\alpha$. It follows that
$(p+e(wX_s)q)|_w\in\alpha L'_w$. This proves divisibility separately
in the two prefix images.

It remains to divide inside the joint image. Lift the first component
divided by $\alpha$ through the projection in \eqref{eq:kernel}, then
subtract $\alpha$ times this lift from $f|_y$. The first component is
now zero. The second belongs to both $\beta L'_{y^+}$ by
\eqref{eq:kernel} and $\alpha L'_{y^+}$ by the preceding paragraph.
Since $L'_{y^+}$ is free and the two distinct linear primes are
relatively prime in the polynomial ring, the intersection equals
$\alpha\beta L'_{y^+}$. By \eqref{eq:kernel} again the remaining pair
is in $\alpha L_y(B)$. This completes the induction.
\end{proof}

In the Lean supplement~\cite{lean}, \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLCoxeterLetters.lean\#L188-L192}{\texttt{coxeterWordDivision}}
verifies \eqref{eq:divide} for the binary evaluation. It assumes the
local action on positive roots, relative primality of distinct root
labels and the congruence $r(f)\equiv f\bmod\alpha$. It proves
division inside the image by simultaneous induction with coprime
cancellation, without requiring a basis for that image.

\subsection{Why a separated column gives a mask}

The test compares a proposed defect set with all earlier subsets.
We next show why an increase of span cannot occur at a subset for
which there is no mask. The argument also explains the role of using
the same transfer at every endpoint.

Write $k=R/R_+$ and allow extension of the coefficient field throughout.
For this argument extend $\prec$ to subsets of different sizes by the
same last-difference rule. Fix any set of relations $\mathcal N\subseteq B$.
A form $\phi:B\to k$ \emph{separates} $A$ at $t$ if it is $R$-linear,
kills $\mathcal N$ and the kernel of restriction to $t$, and satisfies
\[
         \phi(z_A)\ne0,\qquad \phi(z_D)=0\quad(D\prec A).
\]
A form supported in degree $|A|$ automatically kills columns in other
degrees. Such a form tests exactly the original order in that degree.

\begin{lemma}\label{lem:separate}
If $\phi$ separates $A$ at $y$, there is exactly one mask with endpoint
$y$ and defect set $A$. The same form separates $A$ at every $x\le y$.
\end{lemma}

\begin{proof}
For the first assertion we can forget the extra condition on $\mathcal N$.
We induct on the word length. For the empty word only the identity
has a nonzero restriction. In the notation of Proposition~\ref{prop:fibre},
split the form at the last position by
\[
          \phi_0(p)=\phi(p),\qquad \phi_1(q)=\phi(z_m q)
                     \qquad(p,q\in B').
\]

If $m\notin A$, all columns containing $m$ are earlier. Thus
$\phi_1=0$, since the position monomials span $B'$ over $R$.
If $p|_{y^-}=0$, prefix division gives $p|_{y^+}=\beta q|_{y^+}$
for some $q\in B'$. Then $p+(z_m-a_-)q$ vanishes on both parts at
$y$. Its response is $\phi_0(p)$, since $a_-$ acts by zero on $k$.
Thus $\phi_0$ kills the kernel at $y^-$ and separates $A$ there.

If $m\in A$ and $q|_{y^+}=0$, the element $(z_m-a_-)q$ vanishes
on both parts at $y$. Its response is $\phi_1(q)$. Hence $\phi_1$
kills the kernel at $y^+$ and separates $A\setminus\{m\}$ there.
In both cases the earlier-column conditions follow by fixing
membership at $m$. The resulting choice of prefix is forced by
the defect flag, and there is exactly one last bit taking it to $y$.
Induction proves existence and uniqueness.

For the second assertion it suffices to take $x=ry<y$. If $f|_x=0$,
then \eqref{eq:divide} gives $f|_y=\alpha g|_y$ for some $g\in B$.
Consequently $\phi(f)=\alpha\phi(g)=0$. All other conditions on the
form are unchanged. Iterate along a Bruhat chain.
\end{proof}

The checks \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLLabelWitness.lean\#L184-L191}{\texttt{separationReachesOrigin}} and \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLMaskWitness.lean\#L148-L152}{\texttt{uniqueSelectedMask}}
verify the first assertion in the binary model. The check
\href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLMaskWitness.lean\#L155-L160}{\texttt{selectionDescends}} proves the second for one reflection whenever
its root annihilates the target of the form~\cite{lean}.

\begin{corollary}\label{lem:order}
The expansion of $z_A$ in the defect basis of $V_x(B)$ uses only
labels $D$ with $D=A$ or $D\prec A$ and $|D|=|A|$.
\end{corollary}

\begin{proof}
If a column lies outside the span of the earlier ones in its degree,
choose a linear functional killing that span and detecting the column.
Extend it by zero on all other degrees and pull it back to $B$.
The resulting form is $R$-linear into $k$ and separates $A$ at $x$
with $\mathcal N=\varnothing$. By Lemma~\ref{lem:separate}, $A$ is
a defect label. Thus each column without a mask is a combination of
earlier columns of the same degree. Successively substituting these
relations and using the basis in Proposition~\ref{prop:fibre} gives
the assertion.
\end{proof}

\section{The multiplicities at the top summand}\label{sec:top}

We record precisely which character calculation we use. From here
on $\mathbf{s}$ is reduced. In the grading of Elias and Williamson
\cite[Sections~3.2--3.5]{ew} linear forms have degree two and
$M(a)^j=M^{j+a}$. The shifted word is $B(m)$. The subscript $d$
on $V_x$ will continue to mean polynomial degree, before this shift.

Write $H_x$ for the standard Hecke basis with variable $t=q^{-1/2}$,
so $\underline{H}_s=H_s+t$ for a simple reflection. The bar inverts
$t$. By Soergel's theorem as stated in
\cite[Section~3.5 and Theorem~3.5]{ew}, $B(m)$ contains an indecomposable
summand $B_v$ depending up to isomorphism only on $v$. Write
\[
                   B=T\oplus C,\qquad T=B_v(-m).
\]
All these statements can first be applied over the reals. The direct
sums extend to $\mathbb C$, as do the graded Hom calculations below.
Indeed in each degree the bimodule maps between the finite free left
modules here satisfy a finite system of linear equations.

\begin{proposition}\label{prop:character}
For every $x\le v$ and $d\ge0$,
\begin{equation}\label{eq:top}
                   \dim_{\mathbb C} V_x(T)_d=[q^d]P_{x,v}(q).
\end{equation}
Moreover $\operatorname{End}^0(T)=\mathbb C\,\mathrm{id}_T$ in the
category of graded bimodules.
\end{proposition}

\begin{proof}
Write $R_x$ for the left regular module with right multiplication
twisted by $x$, and $\nabla_x=R_x(\ell(x))$. For any graded summand
$M$ of $B$, maps of all degrees satisfy
\[
 \operatorname{Hom}_{R\text{-}R}^{\bullet}(M(m),\nabla_x)
 \ \cong\
 \operatorname{Hom}_R^{\bullet}(L_x(M)(m),R(\ell(x))).
\]
Every bimodule map on the left kills the kernel of restriction to
$x$ over the fraction field and hence before localization, since its
target is torsion free. Every left-linear map on the right respects
the common right twist. The two conventions for the scalar action on
this dual differ only by a graded automorphism.

By Proposition~\ref{prop:fibre}, $L_x(M)$ is a graded direct summand
of a graded free module and is itself graded free. Indeed lift a
homogeneous basis modulo $R_+$. The resulting map from a graded free
module is surjective by graded Nakayama. It splits by graded projectivity,
and the kernel has zero reduction, so the same argument kills it.

Soergel's Hom formula~\cite[Theorem~3.6]{ew} applies with $M(m)$
in the first slot and $\nabla_x$ in the second. Indeed $M(m)$ is a
Soergel bimodule and $\nabla_x$ has a one-step costandard filtration
with character $H_x$. Since the standard basis is orthonormal, the graded
rank of the Hom is the bar of the $H_x$ coefficient of the character of
$M(m)$. A generator of Hom degree $j$ contributes $t^{-j}$ to that
rank. A generator of $L_x(M)$ of polynomial degree $d$ has shifted
degree $2d-m$ and pairs with the generator of degree $-\ell(x)$
in the target. The dual degree is therefore $m-\ell(x)-2d$. It follows
that the character coefficient is
\begin{equation}\label{eq:graded}
             \sum_d \dim_{\mathbb C} V_x(M)_d\,t^{m-\ell(x)-2d}.
\end{equation}

By the character theorem and normalization
\cite[Theorem~1.1 and Remark~3.2]{ew}, the character of $T(m)$ is
$\underline{H}_v$ with $H_x$ coefficient
$t^{m-\ell(x)}P_{x,v}(t^{-2})$. Comparing with \eqref{eq:graded}
gives \eqref{eq:top}. The scalar endomorphism assertion is the
degree-zero consequence of the same Hom formula for $B_v$ with
itself, stated immediately after \cite[Theorem~3.6]{ew}.
\end{proof}

For comparison, the character of $B(m)$ is the product of the
$\underline{H}_{s_i}$. In multiplying $H_w$ by $\underline{H}_s$,
selecting $s$ gives $H_{ws}$ with weight one. Omitting it gives $H_w$
with weight $t$ on an ascent and $t^{-1}$ on a descent. If the numbers
of selected ascents, selected descents, omitted ascents and omitted
descents are $a,b,c,e$, then
\[
           \ell(x)=a-b,\qquad d=b+e,\qquad
           c-e=m-\ell(x)-2d .
\]
Thus \eqref{eq:graded} for the whole word recovers the grading of the
defect basis.

\section{Removing complementary directions}\label{sec:quotient}

Form the finite-dimensional spaces
\[
 V(M)=\bigoplus_{x\le v} V_x(M),\qquad V(B)=V(T)\oplus V(C)
\]
and extend scalars to $\mathbb C(Y)$. Use a common transfer
\[
                         Z=\sum_{F\in\mathcal F}Y_F F
\]
on $B$ and denote all its induced actions by the same letter.
Its degree-$d$ image on $V_x(B)$ is exactly the
span of the columns \eqref{eq:genericcolumns} modulo the extra-letter
columns. Indeed $z_A$ for $|A|=d$ span that degree, and terms of $F$
adding a nonempty multiset vanish on reduction.

\begin{lemma}\label{lem:graph}
The quotient $V(B)/\operatorname{im}Z$ is isomorphic to $V(T)$ by
an isomorphism preserving each endpoint and degree.
\end{lemma}

\begin{proof}
There is just one row at $v$, the all-one mask, since the word is
reduced. Its endpoint image is $R$ and belongs wholly to $T$ by
\eqref{eq:top} and $P_{v,v}=1$. In particular $V_v(C)=0$.
Projection onto $C$ kills the unit of $B$. In fact this projection
acts by a scalar in the lowest degree, spanned by $1$, and evaluation
at the all-one row shows that scalar to be zero. By
Proposition~\ref{prop:transfer}, its action on $V(B)$ is therefore
a specialization of $Z$.

Every transfer acts as zero on the all-one row, since that endpoint
image is generated by the unit. The top-left block of $Z$ comes
from degree-zero endomorphisms of $T$ and is scalar by
Proposition~\ref{prop:character}. It vanishes on this row, so write
\[
                          Z=\begin{pmatrix}0&b\\ c&A\end{pmatrix}.
\]
The block $A$ is invertible over $\mathbb C(Y)$, since specialization
to the projection onto $C$ gives the identity on $V(C)$.

For every $i\ge0$, the composite $bA^i c$ is scalar on $V(T)$.
Indeed its coefficients are induced by composites of bimodule maps
and the summand projections, with source and target $T$ and degree
zero. This scalar also vanishes on the all-one row, since $c$ takes
that row to $V_v(C)=0$. By Cayley--Hamilton, $A^{-1}$ is a polynomial
in $A$ over $\mathbb C(Y)$ if $V(C)\ne0$. Thus in all cases
\[
                                 bA^{-1}c=0 .
\]
For $y=ct+Aa$ this gives $bA^{-1}y=ba$. Conversely, the input
$(0,A^{-1}y)$ maps to $(bA^{-1}y,y)$. We obtain the exact equality
\begin{equation}\label{eq:graph}
           \operatorname{im}Z=\{(bA^{-1}y,y):y\in V(C)\}.
\end{equation}
The surjection $(x,y)\mapsto x-bA^{-1}y$ has this kernel.
All block maps preserve the endpoint and degree, as does $A^{-1}$.
\end{proof}

The linear algebra in this proof has a formal counterpart~\cite{lean}.
Given the invertible block $A$, the scalar composites $bA^ic$ and a
nonzero vector killed by $c$, \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLTopQuotient.lean\#L49-L104}{\texttt{topQuotientEquiv}} constructs the
quotient isomorphism and \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLTopQuotient.lean\#L109-L115}{\texttt{topQuotientFinrank}} computes its dimension.
The application to Soergel bimodules and the grading are proved above.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the quotient of Lemma~\ref{lem:graph}, consider the degree-$d$
columns $z_A$ at $x$ in the order $\prec$. By
Propositions~\ref{prop:span} and~\ref{prop:transfer}, a mask passes the
test exactly when the column of its defect set increases the span
of all preceding columns. By Corollary~\ref{lem:order}, only defect sets
can do so. By Proposition~\ref{prop:fibre}, each such label belongs
to exactly one mask at this endpoint. Each increase contributes one
dimension and the whole list spans, as in \href{https://github.com/jshunia/autoresearch/blob/3ebf64398ba7c82bc388364da2090a6197944a97/ProofAtlas-465/lean/KLOrderedQuotient.lean\#L44-L46}{\texttt{orderedRank}}~\cite{lean}.
The number accepted is therefore
$\dim V_x(T)_d$, proving \eqref{eq:count} by \eqref{eq:top}.

For nesting, apply Lemma~\ref{lem:separate} with
$\mathcal N=Z(B)$ after extension to $\mathbb C(Y)$. A functional
detecting a new column in the quotient pulls back to a separating form
as in Corollary~\ref{lem:order}. At a lower endpoint the same form
factors through its quotient and still detects the column.
To see this directly, suppose $x=ry<y$ for a reflection $r$.
Then \eqref{eq:divide} gives a graded surjection
\begin{equation}\label{eq:edge}
   V_x(B)\longrightarrow V_y(B),\qquad
                    [f|_x]\longmapsto [f|_y].
\end{equation}
Indeed if $f|_x\in R_+L_x(B)$, lift its expression there to an
element of $R_+B$. Subtract this lift and apply \eqref{eq:divide}
to the difference. The map is onto by definition of the images.
It intertwines every transfer, since each is induced from $B$.
It descends through the generic image, taking each column to the
column with the same position label. A dependence on earlier columns
at $x$ therefore persists at $y$. This proves \eqref{eq:nesting}
along reflection edges and hence along Bruhat chains.

Finally suppose $m>0$. The simple reflection $s_m$ acting on the
last tensor factor induces a left-linear involution $J$ interchanging
rows by flipping the last bit. It fixes the unit and twists the right
action by $s_m$. Thus conjugation by $J$ permutes the space of
degree-zero bimodule maps killing the unit. It leaves $z_i$ fixed
for $i<m$ and takes $z_m$ to $\beta_m-z_m$. On the rows at $x$,
\[
                  \beta_m-2z_m=x(X_{s_m})
\]
is a fixed left linear form. Consequently $J$ identifies the reduced
columns of the same label at $x$ and $xs_m$. By
Proposition~\ref{prop:transfer} conjugation is an automorphism on
the full space of induced transfer actions. An invertible change of
parameters does not alter the generic span tests by
Proposition~\ref{prop:span}. The last flip leaves every defect
decision unchanged, so it preserves membership.
\end{proof}

\begin{corollary}\label{cor:injections}
There are weight-preserving injections $\iota_{y,x}:M_y\to M_x$
for $x\le y\le v$, satisfying
$\iota_{z,x}=\iota_{y,x}\circ\iota_{z,y}$ for $x\le y\le z\le v$.
For a nonempty word the selected masks together form a bounded
admissible mask set.
\end{corollary}

\begin{proof}
Copy the defect label and use the reconstruction of Jones and Woo
\cite[Lemma~3.4]{jw}. Start with $w_m=x$. Given $w_i$, choose as $w_{i-1}$ the larger of
$w_i,w_is_i$ if $i$ is in the label and the smaller otherwise.
Set the bit to one if $w_{i-1}\ne w_i$. These choices are forced by
the definition of a defect. By \eqref{eq:nesting} the reconstruction
ends at the identity and yields a selected mask. Uniqueness proves
injectivity and composition.

For boundedness and admissibility use \cite[Definition~3.1]{jw}.
The all-one mask is present, and the last flip was just proved.
The degree bound follows from \eqref{eq:count}. Moreover the
normalized sum
\[
             \sum_{x\le v}\ \sum_{\epsilon\in M_x}
                      t^{m-\ell(x)-2d(\epsilon)}H_x
                    =\underline{H}_v
\]
is bar invariant, as required.
\end{proof}

\section{Two masks of the same degree}\label{sec:example}

We return to the word $12321$ for $4231$ in $S_4$, using one-line
notation and swapping positions by right multiplication. To end at
the identity one must omit the sole $3$. The two $2$ decisions must
then agree, as must the two $1$ decisions. The four rows give the
basis below by Proposition~\ref{prop:fibre}.
\[
 \begin{array}{ccc}
  \toprule
  \text{Mask} & \text{Defect set} & \text{Column}\\
  \midrule
   00000 & \varnothing & 1\\
   01010 & \{4\} & z_4\\
   10001 & \{5\} & z_5\\
   11011 & \{4,5\} & z_4z_5\\
  \bottomrule
 \end{array}
\]
On these rows $z_3=0$, $z_2+z_4=0$ and $z_1+z_5=0$ by
\eqref{eq:right}. We show directly that the generic transfer image
in degree one is the line of $z_4$.

Every transfer vanishes at an endpoint with just one row. Indeed it
preserves the endpoint image and kills the unit, which generates
that image. Five such rows, obtained by multiplying the selected
adjacent transpositions, are
\[
 \begin{array}{c|ccccc}
 \text{Mask}&00110&00111&01100&01110&10110\\
 \text{Endpoint}&1423&4123&1342&1432&2413
 \end{array}
\]
A degree-one output has the form $P+\sum_{i=1}^5 a_i z_i$ with $P$
a left linear form and $a_i$ scalars. Comparing $00110$ and $00111$
forces $a_5=0$. Comparing $01100$ and $01110$ gives $a_4=0$.
Between $00110$ and $10110$ both $z_1$ and $z_4$ increase by $X_1$,
and the other entries are unchanged. Hence $a_1+a_4=0$ and $a_1=0$.
On the identity rows, modulo positive left degrees, only a multiple
of $z_4$ remains.

To attain the line put $p=z_2$, $r=z_2+z_4$ and let $H$ be the
$R$-subalgebra generated by $z_1,z_3,r,z_5$. Every element of $B$
has the form $f+gp$ with $f,g\in H$, since $z_4=r-p$ and
$p^2=(X_2+z_1)p$. Consider
\begin{equation}\label{eq:example}
                    f+gp\longmapsto g(p+X_3-z_3).
\end{equation}
For well-definedness suppose $f+gp=0$. On rows selecting $3$,
$z_3=X_3+p$, so the output vanishes. On other rows flip positions
$2$ and $4$ together. Their letters are equal with no selected letter
between them, so the total $r$ and the prefix before the last letter
stay fixed. All generators of $H$ are unchanged, while $p$ exchanges
$0$ and $X_2+z_1\ne0$. Subtraction gives $g=0$ on these rows.
Lemma~\ref{lem:coordinates} proves well-definedness. The map is
degree-preserving and $H$-linear, kills the unit and commutes with
the slides, which multiply by $z_1+z_5,r,z_3\in H$.

The restrictions of the outputs on $z_4$ and $z_4z_5$ are
$z_4-X_3$ and $(z_4-X_3)z_5$ respectively. This one specialization
therefore attains the whole line in degree one and the full space
in degree two. The generic image does the same, and it vanishes in
degree zero. The surviving columns are $1$ and $z_5$, so the answer
is $00000$ and $10001$, giving $1+q$. No polynomial value entered
the calculation.

There is even a two-slot witness in the integer test for $10001$.
Here $h=1$ and $N=5$. Take $\eta$ to consist of five zero transfers.
At this tag assign $+1$ to $(00000,\{1\})$ and $-1$ to $(10001,\{1\})$.
Set all other slots to zero. The difference kills left linear forms
and $z_4$, so it kills every degree-one transfer output and satisfies
\eqref{eq:tags}. There is no singleton preceding $\{5\}$. The two
entries of $z_5$ in the indicated slots are $0$ and $-1$, so the
response is one. Either slot alone fails the balance for the extra
letter $1$. The witness is therefore a circuit.

The calculation uses a linear system on the entire word even for one
endpoint. For permutations, an individual mask and all its defects
have polynomial-size descriptions. A polynomial-time decision of
the membership test would place each coefficient in $\#\mathrm P$
by guessing one bit per letter and checking the endpoint, degree and
membership. Finding such a decision procedure is a further question.

\section*{AI Assistance Disclosure}

OpenAI's Codex, based on GPT-6, was used in an autoresearch loop and
reported this discovery to the author. It developed the construction
and proof, drafted the manuscript and checked 26 supporting declarations
in Lean. The proof of Theorem~\ref{thm:main} is a written argument.

\end{document}